\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[hidelinks]{hyperref}
\definecolor{ink}{RGB}{28,59,68}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newtheorem{theorem}{Candidate theorem}

\newtheorem{prop}[theorem]{Proposition}
\begin{document}
\begin{center}
{\LARGE\bfseries A 65-cell torus construction for\\[3pt] two weighted progression equations}\par\medskip
{\large Robert Barritz}\par
{Prepared with substantive AI assistance}\par\smallskip
{\small Candidate preprint \enspace$\cdot$\enspace Version 2 \enspace$\cdot$\enspace 23 November 2026}
\end{center}
\begin{abstract}
We construct subsets of an integer interval avoiding every nonconstant solution of either $x+z=2y$ or $x+2z=3y$. A union of 65 open cells of the $24\times24$ torus grid supports a single bounded potential with a quadratic gap for both modular equations. Exact rational certificates verify the gap on domains where a modular carry or unequal lifts displace the center from the lifted weighted mean. A product construction then gives a Behrend lower bound with coefficient $2\sqrt{\log(576/65)}$. The optimized classical simultaneous no-carry sphere estimate gives $2\sqrt{2\log3}$.
\end{abstract}
\noindent\textbf{Assurance status.} The results are provisional. AI-written checkers verified the finite certificates. An outside GPT reviewed the underlying claims in companion notes before the paper was written. Claude reviewed drafts 1 and 3 and checked the certificates. The analytic steps have yet to receive qualified human examination or mechanical verification. No independent human mathematical examination is recorded.

\section{The integer bound}
Let $R_2(N)$ be the largest size of a subset of $\{0,\ldots,N-1\}$ in which, for each $s\in\{1,2\}$, the only solutions to $x+sz=(1+s)y$ have $x=y=z$. All logarithms are natural.
\begin{theorem}\label{thm:main}
Let $\alpha=65/576$ and $L=\log(1/\alpha)$. Set
\[
 K=\frac{11657137829849}{562500000000}.
\]
For every integer $N\ge2$,
\[
 R_2(N)\ \ge\ \frac{\alpha}{1+3\pi eK}\,N\exp\!\left(-2\sqrt{L\log N}\right).
\]
\end{theorem}
This question arose from the bounded-coefficient relation-avoidance condition in the Lean code accompanying Alp\"oge's announcement concerning the Riemann hypothesis \cite{alpo-ann,alpo-norel}. At coefficient bound $H=2$ (called $L$ in \cite{alpo-norel}), that condition is equivalent to avoiding nonconstant solutions of the midpoint and $1{:}2$ weighted equations studied here.

The simultaneous family already occurs in Deng, Tidor and Zhao's pattern-free coloring lemma \cite{dtz}. The improvement is in the leading coefficient of the classical simultaneous digit-sphere guarantee, $2\sqrt{2\log3}$ (\S6). In the two-dimensional product method of Elsholtz, Hunter, Proske and Sauermann \cite{ehps}, the block area controls the leading coefficient. For the two equations together, area $1/9$ reproduces the classical coefficient. We gain one cell beyond that threshold while retaining a \emph{common} potential. The crux is proving the block inequality when the modular center differs from the lifted weighted mean. Sections 3--4 reduce this step to exact certificates on 1,031 domains; convexity handles the rest. Section 5 cuts a product of the block by one potential level interval. Either equation then forces its endpoints close together, and a separated torus orbit pulls the slice back to one integer set.

\newpage
\section{A folded block of area \texorpdfstring{$65/576$}{65/576}}
Represent $\T^2=\R^2/\Z^2$ by $[0,1)^2$. Write $h=24i+j$ for the cell with lower-left corner $(i,j)/24$, and use only its open interior $Q_h$. Put
\[
\begin{split}
 B&=\{24i+j:0\le i,j<8\},\qquad E=\{543,566,567\},\\
 C&=(B\setminus\{0,1,2,3,4\})\cup\{8,193,194\}\cup E,\qquad
 T=\bigcup_{h\in C} Q_h .
\end{split}
\]
All six additions are distinct and outside $B$. Hence $|T|=(64-5+6)/576$. In grid coordinates $U=24x$ put $\widetilde U=U-\mathbf1_{h\in E}(16,8)$ for $x\in Q_h$. This sends the three remote cells to main cells with lower-left corners $(6,7),(7,6),(7,7)$, respectively. The shift $(16,8)/24$ has order three on the torus. In the weighted equation, setting $z=x$ gives $3(y-x)=0$. Exchanging $x,y$ in these repeated-endpoint triples forces $f(x)=f(y)$. The fold enforces this equality on every remote cell and its main partner. Removing $(0,0),(0,1),(0,2)$ avoids additional pairs with $(0,8),(8,1),(8,2)$, respectively. The other two deletions belong to this particular witness; neither has an occupied order-three partner.

\begin{center}\setlength{\unitlength}{3.8pt}\begin{picture}(100,25)
\put(0,5){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(0,6){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(0,7){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(0,8){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(1,0){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(1,1){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(1,2){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(1,3){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(1,4){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(1,5){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(1,6){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(1,7){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(2,0){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(2,1){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(2,2){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(2,3){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(2,4){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(2,5){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(2,6){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(2,7){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(3,0){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(3,1){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(3,2){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(3,3){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(3,4){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(3,5){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(3,6){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(3,7){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(4,0){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(4,1){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(4,2){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(4,3){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(4,4){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(4,5){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(4,6){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(4,7){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(5,0){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(5,1){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(5,2){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(5,3){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(5,4){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(5,5){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(5,6){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(5,7){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(6,0){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(6,1){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(6,2){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(6,3){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(6,4){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(6,5){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(6,6){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(6,7){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(7,0){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(7,1){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(7,2){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(7,3){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(7,4){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(7,5){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(7,6){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(7,7){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(8,1){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(8,2){\color{gray!55}\rule{3.8pt}{3.8pt}}
\put(22,15){\color{ink}\rule{3.8pt}{3.8pt}}
\put(23,14){\color{ink}\rule{3.8pt}{3.8pt}}
\put(23,15){\color{ink}\rule{3.8pt}{3.8pt}}
\multiput(0,0)(1,0){25}{\color{gray!35}\line(0,1){24}}
\multiput(0,0)(0,1){25}{\color{gray!35}\line(1,0){24}}
\put(29,16){\small Origin at lower left; $i$ horizontal, $j$ vertical.}
\put(29,11){\small The three dark cells translate by $-(16,8)$}
\put(29,6){\small onto occupied cells in the main cluster.}
\end{picture}\end{center}

With the integer triples in the appendix, set
\[
 H(u,v)=\max_{1\le j\le22}\frac{A_j+B_ju+C_jv}{9\,000\,000},\qquad
 F(U)=\norm{U}^2/288+H(U),\qquad f(x)=F(\widetilde U).
\]
\begin{prop}\label{prop:block}
The function $f$ is bounded and Borel measurable. With $c=1/2$ it satisfies $\osc_T(f)/c\le K$. For every ordered triple $x,y,z\in T$ and $s=1,2$ with $x+sz=(1+s)y$ in $\T^2$,
\begin{equation}\label{eq:gap}
 f(x)+sf(z)-(1+s)f(y)\ \ge\ c\norm{x-z}^2 .
\end{equation}
Here the distance uses the displayed representatives in $[0,1)^2$; repeated endpoints are included.
\end{prop}
The quadratic supplies curvature at an ordinary weighted mean. The maximum of planes is convex, so adding it preserves that curvature. Its particular slopes supply the inequalities where a modular carry or unequal lifts move the center away from the ordinary mean.

For the range estimate, $F$ is continuous and $f$ is continuous on each open cell. Completing the square with plane 22 bounds $F$ below by $-1454849/1125000000000$. The lifted cells lie in the union of
\[
[1,8]\times[0,8],\quad [0,8]\times[5,8],\quad [0,1]\times[5,9],\quad [1,9]\times[1,3].
\]
Convexity bounds $F$ above by its largest value among the rectangle corners. Substitution gives $F(8,8)=10361899/1000000$ as that largest value. Twice the difference of these bounds is $K<21$.

\newpage
\section{Which modular triples require certificates?}
Write $X=24x=P_x+u$, $Z=24z=P_z+v$ and $Y=24y=P_y+w$, with integer cell corners and offsets in $(0,1)^2$. The modular equation becomes $X+sZ-(1+s)Y=24k$ for $k\in\Z^2$. In each coordinate let $t=24k-(P_x+sP_z-(1+s)P_y)$. Then
\[
 w=(u+sv-t)/(1+s),\qquad 0<u,v<1,\quad t<u+sv<t+s+1 .
\]
The admissible integers $t$ are exactly $-s,\ldots,s$: the open interval of values of $u+sv-(1+s)w$ is $(-(1+s),1+s)$. In each coordinate at most one such integer has the required residue modulo 24. Thus enumeration of the cell triples and these residues covers all open domains. The closure of each domain is the product of two closed polygons with the displayed weak inequalities. Every open-domain triple lies in this closed product, so a lower bound on the product suffices.

Let $r=\mathbf1_{h_x\in E}+s\mathbf1_{h_z\in E}-(1+s)\mathbf1_{h_y\in E}$. The displacement of the lifted mean is $\Delta=24k-r(16,8)$. If $\Delta=0$, then $3\mid r$. For $s=1$ this forces $r=0$ and all three indicators agree. For $s=2$, reduction modulo three gives equal endpoint indicators. Thus in every ordinary domain ($\Delta=0$) the endpoint difference is unchanged by lifting. Jensen's inequality for $H$ and the quadratic identity give
\[
 F(\widetilde X)+sF(\widetilde Z)-(1+s)F(\widetilde Y)
 \ \ge\ \frac{s}{288(1+s)}\norm{X-Z}^2
 \ \ge\ \frac{1}{1152}\norm{X-Z}^2=c\norm{x-z}^2.
\]

\begin{center}
\begin{tabular}{lrrr}\toprule
Equation & Ordinary & Nonzero $\Delta$ & Total\\\midrule
Midpoint, up to endpoint exchange &4,323&63&4,386\\
Weighted, both endpoint orders &10,637&968&11,605\\\midrule
Total &14,960&1,031&15,991\\\bottomrule
\end{tabular}
\end{center}
For nonzero displacement the distinction between the two distances can be substantial. With $s=1$ and cells $(h_x,h_y,h_z)=(24,7,543)$, take
\[
 X=(7/4,1/4),\quad Y=(1/4,31/4),\quad Z=(91/4,61/4).
\]
Then $X+Z-2Y=(24,0)$. The squared endpoint distance is $666$ in the original grid coordinates and $74$ after lifting. Substitution in \eqref{eq:gap}, using $666/1152$ on the right, gives a positive residual of $7411217/1800000$. The fold shift is nonintegral in the unit torus. Here the squared shortest torus distance in grid units is $3^2+9^2=90>74$. Section 5 uses the original representative distance, which bounds the torus distance from above.

\newpage
\section{The exact finite step}
On a nonordinary domain let $R$ be the left side of \eqref{eq:gap} minus its right side. Write $\ell_j$ for plane $j$. Replacing the center maximum $H(\widetilde Y)$ by $\ell_j(\widetilde Y)$ gives $R_j$. The center has negative coefficient, hence $R=\min_j R_j$. At any host we discard a plane if another dominates it at all four corners, strictly at one or more. Affinity extends the dominance to the entire cell; a chain of dominations ends at a retained plane. This works at both the center and the endpoints.

Let $\xi=(u_1,v_1,u_2,v_2)$ and $D\xi=(u_1-v_1,u_2-v_2)$. Introduce $r_x,r_z$ bounded below by all retained planes at the respective lifted endpoints. The residual for center $j$, at the actual endpoint maxima, is
\[
 \beta+\lambda\cdot\xi+r_x+s r_z+a_s\norm{D\xi}^2,
 \qquad a_s=\frac{s}{288(1+s)}-\frac1{1152}>0.
\]
Indeed the homogeneous quadratic terms in each coordinate follow from
$u^2+s v^2-(u+sv)^2/(1+s)=s(u-v)^2/(1+s)$; shifts of the three points and the original distance leave an affine remainder. The coefficients $\beta,\lambda$ come from those shifts and the chosen center plane.

For each rational tangent $q$ in a certificate impose
$2a_s q\cdot D\xi-\eta\le a_s\norm q^2$. Taking $\eta=a_s\norm{D\xi}^2$ satisfies every such inequality since the error is $a_s\norm{D\xi-q}^2$. Write all polygon, endpoint and tangent constraints as $Az\le b$ for $z=(\xi,r_x,r_z,\eta)$ and put $g=(\lambda,1,s,1)$. The certificate supplies rational $\mu\ge0$ with
\[
 g+A^{\mathsf T}\mu=0,\qquad \gamma=\beta-b^{\mathsf T}\mu\ge0.
\]
Thus $\beta+g\cdot z=\gamma+\mu^{\mathsf T}(b-Az)\ge0$. Substitution of the actual maxima and quadratic gives $R_j\ge0$ everywhere on the domain.

The supplement supplies one such certificate for every retained center in every nonordinary domain, 3,261 cases in total. A second checker enumerates the original carries and verifies the identities by expanding polynomials over the rationals. Both validate every stored bound, including the two with $\gamma=0$. Each bound applies after subtraction of the required margin in $R_j$. This completes the proof of Proposition~\ref{prop:block}.

\paragraph{Reading a certificate.}
Each line of \texttt{geometry/certificates.jsonl} is
$[\mathrm{key},[Q,P,\gamma]]$. The key is $[s,h_x,h_y,h_z,j-1]$ for appendix plane $j$.
$Q$ lists rational tangent vectors in order; $P$ lists pairs (zero-based row number, positive multiplier). Unlisted multipliers are zero.
Build the rows of $Az\le b$ in this order: for each component of $\xi$, its lower then upper box bound; for each coordinate, the lower then upper bound on $u+sv$; the retained plane inequalities at $x$, then at $z$, each in appendix order; finally the tangents in $Q$. Write lower bounds with both sides negated. For instance the first key $[1,24,7,543,21]$ checks plane 22 on the worked domain of \S3. The two zero bounds have keys $[2,8,24,31,21]$ and $[2,31,24,8,21]$.

\newpage
\section{From a common potential to one integer set}
Following the product and pullback method of \cite[\S\S2--3]{ehps}, fix $m\ge1$ and take the sum $F_m$ of $f-\inf_T f$ on $T^m\subset\T^{2m}$. Its range lies in $[0,mM]$ where $M=\osc_T(f)\le cK$. Choose
\[
 \rho^2=\frac{(m!)^{1/m}}{\pi N^{1/m}},\qquad w=c\rho^2/3.
\]
Partition the range into half-open intervals of width $w$, using the floor of the value divided by $w$ as index. The measure of $T^m$ is $\alpha^m$. Some inverse image $S$ of one interval has measure
\[
 |S|\ge\frac{\alpha^m}{1+3mK/\rho^2}.
\]
For a triple in $S$ satisfying either modular equation, summing \eqref{eq:gap} gives
\[
 c\norm{X-Z}^2\le F_m(X)+sF_m(Z)-(1+s)F_m(Y)<(1+s)w\le c\rho^2,
\]
where $X,Z$ now denote product points in the unit cube. Hence the shortest torus distance between the endpoints is $<\rho$. Using one potential here pays for just one slice.

The open torus ball of radius $\rho$ is the projection of the Euclidean ball. Partitioning the latter over translates of the unit cube shows that the projected measure is at most $\pi^m\rho^{2m}/m!=1/N$, including when projected pieces overlap. For Haar-uniform $v\in\T^{2m}$, each multiple $tv$ with $1\le t<N$ is Haar-uniform. By the union bound, with probability at least $1/N$ none belongs to the open ball about zero. Fix such a $v$; symmetry also separates negative multiples.

Averaging over $u\in\T^{2m}$ gives some translate with at least $N|S|$ integers $n\in\{0,\ldots,N-1\}$ satisfying $u+nv\in S$. Take these integers as $A$. An integer solution induces a modular one since the coefficients sum to zero. Every nonconstant solution has distinct endpoints. Their images would have distance both $<\rho$ by slicing and $\ge\rho$ by separation. Therefore $A$ avoids both equations.

For each $m$ this gives
\[
 R_2(N)\ge \frac{N\alpha^m}{1+3\pi K m N^{1/m}/(m!)^{1/m}}
 \ge \frac{N}{1+3\pi e K}\exp\left(-mL-\frac{\log N}{m}\right),
\]
using $\log(m!)\ge\int_1^m\log t\,dt\ge m\log m-m$. Set $t=\sqrt{\log N/L}$ and $m=\lceil t\rceil$. Then $mL+\log N/m=2\sqrt{L\log N}+L(m-t)^2/m\le2\sqrt{L\log N}+L$. Since $e^{-L}=\alpha$, Candidate theorem~\ref{thm:main} follows.

\newpage
\section{The classical comparison and its scope}
Encode $d$ digits from $\{0,\ldots,q-1\}$ in base $3(q-1)+1$. In both equations all sums in any digit are smaller than the base. Each integer solution therefore gives the same weighted mean in every coordinate. On a single level of squared Euclidean norm, strict convexity forces equal endpoints. Some level has at least $q^d/[d(q-1)^2+1]$ points. This argument also follows by taking weight bound three in Yekhanin's integer lemma \cite{yek}, or by specializing the integer construction in the proof of \cite[Lemma A.4]{fms} to three inputs. Repeating an endpoint gives the weighted equation; inserting the center as the third input gives the midpoint equation.

For $(3q-2)^d\le N$, choose the largest fitting $q$. When $d$ is of order $\sqrt{\log N}$, $q=N^{1/d}/3+O(1)$, so digit rounding contributes $o(1)$ to $d\log q$. The logarithmic density loss in this guarantee is
\[
 d\log 3+2\log N/d+O(\log\log N).
\]
Taking $d$ near $\sqrt{2\log N/\log3}$ yields $C_0=2\sqrt{2\log3}$. The coefficient in Candidate theorem~\ref{thm:main} is $C=2\sqrt{\log(576/65)}$. In particular
\[
 C_0^2-C^2=4\log(65/64)>0,\qquad
 C_0=2.96460761\ldots,\quad C=2.95412957\ldots .
\]
The reduction is approximately $0.35344\%$ of $C_0$. It compares asymptotic guarantees for the same pair of equations. The finite prefactors can matter at any particular $N$.

Ruzsa's averaging theorem \cite{ruzsa} and the coloring result of Deng, Tidor and Zhao \cite{dtz} already imply simultaneous existence at Behrend scale. The midpoint construction of \cite{ehps} controls a single equation. A bounded search by the AI assistant credited in \texttt{VERIFICATION.md} on 23 November 2026 identified no published simultaneous interval construction with leading coefficient at most $C$; bibliographic priority and the optimal coefficient remain open. Candidate theorem~\ref{thm:main} is an existence statement for the fixed weights.

\paragraph{Research standard, status and verification.}
The author uses the \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), his own published protocol, v2.6, editorial edition 2 \cite{aimr}. The principal claims have candidate status under this protocol. The geometric proof is computer-assisted. The transfer and coefficient comparison are analytic. The work received substantive AI assistance and independent AI review at the scopes stated on page 1. The companion \texttt{VERIFICATION.md} documents contributions, reviewed versions and verification evidence. The author retains responsibility for the paper. Report a correction at \url{https://tally.so/r/XxVr7O}, identifying the edition and affected statement. Released editions are preserved, and substantive corrections are linked to the affected version.

\newpage
\appendix
\section{The 22 affine planes}
Divide $A_j+B_j u+C_j v$ by $9\,000\,000$ before taking the maximum. Planes 1--11 appear on the left and 12--22 on the right.
\begin{center}\small
\begin{tabular}{rrrr@{\qquad}rrrr}\toprule
$j$&$A_j$&$B_j$&$C_j$&$j$&$A_j$&$B_j$&$C_j$\\\midrule
1&-753054291&24177224&80995988&12&-17921763&167834&1882586\\
2&-324198189&27813179&23868731&13&-13263948&773651&1342559\\
3&-297887445&24524336&23868731&14&-13247730&772283&1340858\\
4&-296928432&24447269&23800232&15&-7266195&1149482&-2994874\\
5&-293759955&24177224&23584196&16&-7170678&1137791&-2989033\\
6&-278595261&23586878&21346652&17&-5176845&167105&466472\\
7&-266909409&22126142&21346652&18&548091&172946&-2410126\\
8&-212862330&17743952&16964462&19&1102392&-196783&-756538\\
9&-74351682&4445876&7257053&20&1256895&-299599&-3546061\\
10&-24752142&1638353&2577854&21&1259793&-301768&-289870\\
11&-18354447&1141445&1894601&22&1271484&-310543&-250000\\
\bottomrule\end{tabular}
\end{center}
\paragraph{Reproduction.} Extract the companion proof archive and run \texttt{python -B replay.py} from its root with assertions enabled. The script checks file hashes and runs both rational checkers, seven corruption tests and the numerical comparison. Certificate checking requires only the Python standard library. The supplementary report identifies the files that establish each premise.

\end{document}